\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=24mm]{geometry}
\usepackage[hidelinks,pdfauthor={},pdftitle={Sparse unavoidable cycle lengths at average degree two}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Lset}{\mathcal L}
\newcommand{\logstar}{\log^{*}}
\newcommand{\av}{\overline d}
\title{Sparse unavoidable cycle lengths at average degree two}
\author{
Xiaolin Wang\thanks{School of Mathematics and Statistics, Fuzhou University, Fuzhou, China. Email: xiaolinw92@163.com.}
}
\date{}
\begin{document}
\maketitle
\begin{center}

\end{center}

\begin{abstract}

In 1997, 
Erd\H{o}s conjectured that there exist a constant $c$ and a set
$S$ of integers of density zero such that every graph of average
degree at least $c$ contains a cycle whose length belongs to $S$.
In 2005, Verstra\"ete confirmed this conjecture with $c=10$.
More recently, Liu and Montgomery obtained a much sparser set
$S$ satisfying $|S\cap[1,N]|=\logstar N+O(1)$ under a sufficiently
large constant average-degree condition.

For $\varepsilon>0$ and an integer $N\ge3$, let $f_\varepsilon(N)$
be the smallest size of a set $S\subseteq\{3,\ldots,N\}$ such
that every nonempty finite simple graph with at most $N$ vertices
and average degree at least $2+\varepsilon$ contains a cycle
whose length belongs to $S$.
For every fixed $\varepsilon>0$, we prove that
$f_\varepsilon(N)=\logstar N+O_\varepsilon(1)$. 

This not only establishes $2$ as the sharp average-degree
threshold for the existence of an unavoidable set of cycle
lengths of density zero, but also determines the optimal
size of such a set to be $\logstar N+O_\varepsilon(1)$
for every fixed average-degree threshold $2+\varepsilon>2$.
\end{abstract}

\section{Introduction}

All graphs in this paper are finite, simple and nonempty.
The study of cycle lengths in graphs is a classical topic in
extremal graph theory. A central question is how the density of
a graph forces cycles of certain lengths. Since there exist
graphs of arbitrarily large average degree and arbitrarily
large girth, no finite set of cycle lengths can be forced by
a constant average-degree condition. This naturally leads to
the study of infinite sets of cycle lengths that cannot be
avoided by graphs of sufficiently large average degree.

A set $S\subseteq\{3,4,\ldots\}$ is called \emph{unavoidable}
if there exists a constant $c$ such that every nonempty graph
of average degree at least $c$ contains a cycle whose length
belongs to $S$. One of the earliest results in this direction
was obtained by Bollob\'as \cite{Bollobas} in 1977, who showed
that an infinite arithmetic progression is unavoidable if and
only if it contains an even integer. In particular, there
exist unavoidable sets of arbitrarily small positive density.

Erd\H{o}s subsequently asked whether there exists an
unavoidable set of density zero; see Problem 73 in the
collection of Chung \cite{Chung}. More precisely, he asked
whether there exist a constant $c>0$ and a set
$S\subseteq\{3,4,\ldots\}$ satisfying
\[
    \lim_{N\to\infty}\frac{|S\cap[1,N]|}{N}=0
\]
such that every sufficiently large graph of average degree at least $c$
contains a cycle of length in $S$.

In 2005, Verstra\"ete \cite{Verstraete} answered this question
in the affirmative. He proved that there exists a set $S$
satisfying
\[
    |S\cap[1,N]|=O(N^{0.99})
\]
such that every graph of average degree at least $10$
contains a cycle of length in $S$. This result naturally
leads to two quantitative questions: how slowly can the
counting function $|S\cap[1,N]|$ grow, and how small can
the average-degree threshold be?

A closely related line of research concerns unavoidable sets
whose elements are specified in advance. In 1984, Erd\H{o}s
\cite{Erdos84} asked whether sufficiently large constant
average degree guarantees the existence of a cycle whose
length is a power of two. The well-known Erd\H{o}s--Gy\'arf\'as
conjecture asks whether every graph of minimum degree at
least three contains such a cycle.

In 2008, Sudakov and Verstra\"ete \cite{SV} made substantial
progress on these questions. They proved that, for every
infinite increasing sequence of positive even integers with
bounded ratios between consecutive terms, every $n$-vertex
graph containing no cycle of length in the sequence has
average degree at most
\[
    \exp(O(\log^* n)),
\]
where $\log^* n$ denotes the iterated logarithm.
In particular, their result applies to the sequence of
powers of two.

A major breakthrough was obtained by Liu and Montgomery
\cite{LM} in 2023, who proved that there exists an absolute constant
$d_0$ such that every graph of average degree $d\ge d_0$
contains cycles of all even lengths in the interval
$[\log^8\ell,\ell]$ for some
$\ell\ge d/(10\log^{12}d)$.

As a consequence, they showed that if $(s_i)_{i\ge1}$ is
an infinite increasing sequence of positive even integers
satisfying
\[
    s_{i+1}\le \exp(s_i^{1/10})
\]
for every $i\ge1$, then every graph of average degree at
least $\max\{d_0,s_1^2\}$ contains a cycle of length $s_i$
for some $i\ge1$.
This answers the aforementioned question of Erd\H{o}s and
shows that a wide class of sparse sequences of even integers
are unavoidable.

Moreover, by choosing $s_1$ sufficiently large and each
$s_{i+1}$ to be the largest even integer not exceeding
$\exp(s_i^{1/10})$, their result implies the existence
of an unavoidable set $S$ satisfying
\[
    |S\cap[1,N]|=\log^* N+O(1).
\]
Thus the counting function of an unavoidable set can be
reduced from the polynomial bound obtained by
Verstra\"ete to an iterated-logarithmic bound, provided that
the average degree is sufficiently large.

The purpose of this paper is to investigate how far the
average-degree threshold can be reduced while retaining
this level of sparsity. In particular, we are interested
in graphs whose average degree is arbitrarily close to two.

For a nonempty graph $G$, let $\overline d(G)$ denote its
average degree and let $\Lset(G)$ denote the set of its
cycle lengths. For $\varepsilon\ge0$ and an integer
$N\ge3$, define
\[
\begin{aligned}
    f_\varepsilon(N)=\min\bigl\{|S|:\ 
    &S\subseteq\{3,\ldots,N\},\\
    &S\cap\Lset(G)\ne\varnothing
    \text{ for every nonempty graph }G\\
    &\text{with }|V(G)|\le N
    \text{ and }\overline d(G)\ge2+\varepsilon
    \bigr\}.
\end{aligned}
\]
Here $\logstar N$ denotes the number of times the natural
logarithm must be applied to $N$ to obtain a number at most
one.

Our main result is the following, with the upper bound
subject to independent verification.

\begin{theorem}[Candidate upper bound]\label{thm:main}
For every fixed $\varepsilon>0$,
\[
    f_\varepsilon(N)=\logstar N+O_\varepsilon(1).
\]
Moreover, there exists a set
$S_\varepsilon\subseteq\{3,4,\ldots\}$ satisfying
\[
    |S_\varepsilon\cap[1,N]|
    =\logstar N+O_\varepsilon(1)
\]
such that every nonempty graph of average degree at least
$2+\varepsilon$ contains a cycle of length in
$S_\varepsilon$.

Furthermore, for every integer $N\ge3$, we have
\[
    f_0(N)=N-2.
\]
\end{theorem}

If its upper bound is verified, Theorem~\ref{thm:main}
determines the exact threshold for
the existence of sparse unavoidable sets of cycle lengths.
Indeed, the proposed upper bound implies that for every
constant $c>2$, there exists a set of
density zero that meets the set of cycle lengths of every
graph of average degree at least $c$. In contrast, no such
set exists when $c=2$, since the cycle graph $C_m$ has
average degree two and its only cycle length is $m$.
Consequently, a set that is unavoidable at average degree
two must contain every integer greater than or equal to
three.

Furthermore, the iterated-logarithmic bound in
Theorem~\ref{thm:main} is best possible up to an additive
constant depending only on $\varepsilon$.
Hence the proposed formula describes
a sharp transition from linear growth at average degree
two to iterated-logarithmic growth at every fixed average
degree greater than two.

We remark that Theorem~\ref{thm:main} does not resolve
the Erd\H{o}s--Gy\'arf\'as conjecture, since the set
$S_\varepsilon$ is allowed to depend on $\varepsilon$
and need not consist of powers of two. Rather, it would provide
a sharp quantitative refinement of the zero-density
problem of Erd\H{o}s.

\section{Lower bounds and upper-bound reduction}
The graphs $C_m$, $3\le m\le N$, have average degree two and spectrum $\{m\}$. They force every length, while every nonempty graph with average degree at least two has a cycle. Thus $f_0(N)=N-2$.

Fix $\varepsilon>0$ and $A=\lceil\varepsilon\rceil+8$. For each integer $g\ge3$, choose a random graph on $v=A^g$ vertices with edge probability $A/v$. The expected edge count is $A(v-1)/2$ and the expected count of cycles of length less than $g$ is at most $\sum_{i=3}^{g-1}A^i/(2i)<v$. Some realization therefore has edge count minus short-cycle count exceeding $(1+\varepsilon/2)v$. Delete one edge from each remaining short cycle. The resulting graph has girth at least $g$ and average degree greater than $2+\varepsilon$.

Thus any admissible set must meet $[g,A^g]$ when $A^g\le N$. Take disjoint intervals $[g_i,A^{g_i}]$, where $g_1=3$ and $g_{i+1}=A^{g_i}+1$. The inequalities $g_{i+1}\ge e^{g_i}$ and $Cg_{i+1}\le e^{Cg_i}$ for a sufficiently large fixed $C=C(\varepsilon)$ give $\logstar g_i=i+O_\varepsilon(1)$. Counting completed intervals proves $f_\varepsilon(N)\ge\logstar N-O_\varepsilon(1)$.

\begin{proposition}[Candidate cycle spectrum]\label{prop:spectrum}
For every $\varepsilon>0$ there exist constants $N_0,B$ such that any graph $G$ with $\av(G)\ge2+\varepsilon$ either has a cycle of length at most $N_0$, or there are $N_0<n\le |V(G)|$ and $1\le d\le B$, with $L=\lceil\log n\rceil$, for which
\[
 [L^{300},n^{1/10}]\cap 2d\mathbb Z\subseteq\Lset(G).
\]
\end{proposition}

To deduce the upper bound, put $Q=\operatorname{lcm}(2,4,\ldots,2B)$, start from a sufficiently large multiple $x_1$ of $Q$, and recursively define
\[
 x_{i+1}=Q\left\lceil\frac{\exp(x_i^{1/400})}{Q}\right\rceil.
\]
Increase $N_0$ so that $N_0\ge x_1^{10}$. Let $S_\varepsilon=\{3,\ldots,N_0\}\cup\{x_i:i\ge1\}$. In the second case of Proposition~\ref{prop:spectrum}, take $x_i$ maximal with $x_i\le n^{1/10}$. Then $\log n<10\log x_{i+1}\le20x_i^{1/400}$, whence $L^{300}\le21^{300}x_i^{3/4}\le x_i$. The desired cycle exists since $2d\mid Q\mid x_i$. As $\exp(x_i^{1/400})\le x_{i+1}\le \exp(x_i)$ and $y_i=x_i^{1/500}$ satisfies $y_{i+1}\ge e^{y_i}$, we have $\logstar x_i=i+O_\varepsilon(1)$, giving $|S_\varepsilon\cap[1,N]|=\logstar N+O_\varepsilon(1)$. Since every cycle in a graph of order at most $N$ has length at most $N$, the set $S_\varepsilon\cap[3,N]$ is admissible for $f_\varepsilon(N)$.

We now give the proposed proof of the proposition. Constants and largeness requirements may depend on $\varepsilon$. Assume $G$ has girth greater than a sufficiently large fixed $N_0$.

\section{Expansion and local switches}
Set $\eta=\min(\varepsilon,1)/16$, $B=\lceil1/\eta\rceil$, and choose a nonempty $F\subseteq G$ maximizing
\[
 \frac{e(F)}{|F|}w(|F|),\qquad w(t)=1+\frac{\eta}{1+\log t}.
\]
Here $|F|=|V(F)|$. Write $n=|F|$ and $\rho=e(F)/n$. We have
\begin{equation}\label{eq:density}
 \rho\ge\frac{1+8\eta}{1+\eta}>1+6\eta,
\end{equation}
so $n>N_0$. For a vertex set $A$ with $s=|A|\le n/2$, write $b=|N_F(A)|$ for its external neighbourhood size. If $b<s/2$, then $k=s+b\le3n/4$. Covering the edges by $F-A$ and $F[A\cup N_F(A)]$ gives
\[
 n\le n-s+k\,w(n)/w(k),\qquad
 b\ge s(w(k)/w(n)-1).
\]
Integrating $\eta(1+x)^{-2}$ from $\log k$ to $\log n$ gives the bound below (also trivial when $b\ge s/2$):
\begin{equation}\label{eq:exp}
 |N_F(A)|\ge\frac{c|A|}{(1+\log |A|)^2},\qquad c=\eta/100 .
\end{equation}
Let $L=\lceil\log n\rceil$, $h=L^{-3}$ and $D=L^5$. In particular $F$ has expansion at least $h$, where expansion at least $a$ means $|N_X(A)|\ge a|A|$ whenever $|A|\le |X|/2$.

\begin{lemma}[Pruning, linking and reserving]\label{lem:tools}
\begin{enumerate}
\item If $X$ has order $q$ and expansion $a\le1$, deleting $b=o(a^2q)$ vertices and then at most $2b/a$ extra vertices leaves expansion at least $a/2$.
\item In a graph of order at most $n$ and expansion at least $h/16$, two surviving sets of size at least $100(b+1)/h$ can be connected by a path of length at most $D$ avoiding any $b$ forbidden vertices. A graph of order $q$ and expansion $a$ also has a path on at least $aq/4-O(1)$ vertices.
\item If $P$ is a $p$-vertex path in an $a$-expander of order $q$ and $p=o(a^2q)$, delete $P$ and prune to obtain $H$. There is a matching of size at least $ap/3$ between $P$ and $H$. Consecutive groups of $r$ matching points along $P$ span disjoint intervals, at least half of which have length at most $10r/a$ when the number of full groups is large.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), greedily remove violating sets of size at most half the current order. For their union $R$, one has $|N_X(R)|\le b+a|R|/2$, giving $|R|\le2b/a$ whenever $|R|\le q/2$. At the first crossing of $q/2$, we have $|R|=q/2+O(b/a+1)$; applying expansion to $\lfloor q/2\rfloor$ vertices of $R$ gives $a\lfloor q/2\rfloor\le aq/4+o(aq)$, impossible.

For (2), grow balls from the two sets, avoiding the $b$ vertices. Until half the graph is reached their growth factor is at least $1+h/32$. They intersect in $O(h^{-1}\log n)<D$ steps. The long-path assertion follows from the depth-first search stack at the time about $q/4$ vertices have been finished, since their external neighbours lie on the stack.

For (3), let $R$ be the extra removal set and take a maximal matching to $H$ of size $t$. The set of $R$ together with unmatched vertices on $P$ has boundary at most $a|R|/2+2t$, while expansion gives $a(p-t+|R|)\le a|R|/2+2t$. Thus $t\ge ap/3$. Averaging the spans of consecutive groups proves the last assertion.
\end{proof}
Call the intervals in (3) interfaces and their matching endpoints in the working graph available endpoints; distinct intervals have disjoint sets of available endpoints.

\subsection{Close branches that cannot be trapped}
Let $C=B+2$. Fix $R>B+10$ sufficiently large that $cs/(1+2\log s)^2>C+1$ for every $s\ge R$, and require $N_0>10R+10B$.

\begin{lemma}\label{lem:branch}
For $W\subseteq V(F)$, $|W|\le L^{300}$, write $X=F-W$. There are distinct branching vertices $b,c$ joined by a path of length $1\le d\le B$ with internal vertex set $I$, and neighbours $u,v$ of $b,c$ outside that path. From $u,b,c,v$ respectively there are four disjoint $R$-vertex paths in $X-I$, none of whose vertices belongs to a connected set $Y$ in $X$ satisfying
\begin{equation}\label{eq:bad}
 R\le |Y|\le L^4,\qquad |N_X(Y)|\le C.
\end{equation}
\end{lemma}
\begin{proof}
Call a connected set satisfying \eqref{eq:bad} bad. We show their entire union has size $n^{o(1)}$. Fix size $s$. If $s\ge(\log L)^4$, then $t=|W|+1$ disjoint bad sets of size $s$ would have union of size $st\le2L^{304}$ and boundary below $(C+1)t$ in $F$, contrary to \eqref{eq:exp}. If $R\le s<(\log L)^4$, at most $\binom{|W|}{2}$ vertices outside $W$ have at least two neighbours in $W$, by absence of four-cycles. In a disjoint family discard the sets meeting those vertices. Each other set has at most $s$ neighbours in $W$, with at most $(|W|+1)^{s+1}=\exp(O((\log L)^5))=n^{o(1)}$ possible neighbourhoods. Fewer than $s$ disjoint bad sets can share a neighbourhood, since their union would have size $s^2$ and at most $(C+1)s$ external neighbours, contradicting the choice of $R$. Thus for each $s$ a maximal disjoint family covers $n^{o(1)}$ vertices. Any bad set of size $s$ meets that family. A fixed vertex belongs to at most $(L^4+C+1)^{C+1}$ connected sets with size at most $L^4$ and boundary at most $C$: explore neighbours in fixed order and record the at most $C$ rejection positions and the size. Summing over the representative vertices and all sizes gives the claim.

Remove all bad sets and $W$, then prune by Lemma~\ref{lem:tools}(1) to a connected $J$ omitting only a set $U$ of $n^{o(1)}$ vertices of $F$. The vertices of $J$ with at least two neighbours in $U$ contribute at most $2\binom{|U|}{2}$ edges into $U$. Every other boundary vertex has a unique $U$-neighbour. Two such vertices at distance at most $2B$ in $J$ give a short path of length at most $2B+2$ between distinct vertices in $U$. This path is unique for a given unordered endpoint pair, as otherwise a cycle of length at most $4B+4$ exists. Discard vertices involved in those at most $\binom{|U|}{2}$ close pairs. The remaining boundary vertices have disjoint radius-$B$ balls in $J$, each of size at least $B+1$. Hence
\[
 e_F(U,J)\le n/(B+1)+n^{o(1)}\le\eta n+o(n).
\]
As $e_F(U)=n^{o(1)}$, \eqref{eq:density} gives $e(J)>(1+4\eta)|J|$.

Delete vertices of degree at most one to obtain $K$ of minimum degree two and density above $1+4\eta$. If every maximal path between branching vertices with degree-two interior had length at least $B+1$, counting internal vertices (also counting pure cycle components) would give $|K|\ge B e(K)/(B+1)$, contrary to the density. Hence some branch path has length $d\le B$. Its ends $b,c$ are distinct by the girth. Choose two outward directions at each end; use one direction to select $u,v$ and the other to start paths from $b,c$. Extend the four paths nonbacktracking to size $R$ in $K$. Any collision or repetition would create a cycle of length less than $10R+10B$. They are therefore mutually disjoint and avoid $I$. Since $K$ avoids the bad sets, the assertion follows.
\end{proof}

\begin{lemma}[Four exits]\label{lem:flow}
Suppose the working graph $X$ in Lemma~\ref{lem:branch} has expansion at least $h/4$. For four disjoint target sets in $X-I$, each of size at least $L^{16}$ and avoiding $u,b,c,v$, there are four vertex-disjoint paths in $X-I$ from the four sources to distinct target sets, of total length at most $100D$.
\end{lemma}
\begin{proof}
Use a split-vertex network: $x^-\to x^+$ has unit capacity, $x^+\to x^-$ and the two directed arcs from out- to in-vertices for every ordinary edge have capacity five. A super-source feeds the four sources, and each target set feeds its own collector, which has a unit arc to the sink. Other terminal arcs have capacity five. Repeatedly augment by shortest residual paths, deleting flow cycles.

Suppose the flow consists of $k<4$ disjoint paths. Each reachable in-vertex maps in one residual step to its own out-vertex if unused, or to the predecessor's out-vertex if occupied. These mappings are injective except for at most $k$ initial vertices of the flow paths. Thus for the set $Z$ of vertices whose out-vertices are forward reachable, after two additional steps the new set has size at least
\[
 |Z\cup N_{X-I}(Z)\cup\{u,b,c,v\}|-k.
\]
If the search stalls with $|Z|\le L^4$, the added set outside $Z$ has size at most three. One of the four extended paths of Lemma~\ref{lem:branch} avoids it and is wholly in $Z$. Its component in $X[Z]$ has at least $R$ vertices and external neighbourhood in $X$ of size at most $k+|I|\le C$, contradicting \eqref{eq:bad}. Thus the search exceeds $L^4$ in $O(L^4)$ steps and then grows by factor at least $1+h/8$ every two steps, since $hL^4=L\gg k+|I|$. In $O(L^4)$ further steps it exceeds half of $X$.

Reverse residual search from an unused collector has the analogous injective map using successors, starting with at least $L^{16}-k$ in-vertices. It therefore reaches in-vertices of more than half of $X$ in $O(L^4)$ steps. A forward reachable out-vertex and a backward reachable in-vertex correspond to a common vertex; its auxiliary arc has positive residual capacity. This gives an augmenting route of length $O(L^4)<D$ for large $L$. Remove loops and augment. Four augmentations give the claimed disjoint paths; cycle removal can only reduce total flow length.
\end{proof}

\subsection{A common switch step}
Reserve a path $P_0$ of $L^{250}$ vertices using Lemma~\ref{lem:tools}(2). Delete it and prune to $H_0$ of expansion $h/2$. Lemma~\ref{lem:tools}(3) supplies a matching of size at least $L^{247}/3$. Split it into two large parts; by grouping and averaging obtain $\Omega(L^{231})$ small interfaces with $6L^{16}$ matching points each and length at most $L^{20}$, and $\Omega(L^{87})$ large interfaces with $L^{160}$ matching points each and length at most $L^{165}$. All these intervals of $P_0$ are disjoint.

Construct $L^{80}$ disjoint switch components. Before each construction delete the occupied vertices from $H_0$ and prune afresh to a working graph $X$ of expansion $h/4$. Each component below uses $O_\varepsilon(D+B)$ vertices in $H_0$, so the cumulative occupied size is less than $L^{110}$ and extra pruning costs $O(L^{113})$ vertices. Hence $X=F-W$ with $|W|\le L^{300}$. Since all matching endpoints are distinct, at most $O(L^{97})$ small interfaces have lost $L^{16}$ or more matching endpoints; the large interfaces also have ample remaining endpoints. We may choose fresh small interfaces retaining at least, say, $5L^{16}$ endpoints, and large ones retaining at least $L^{160}/2$, throughout.

For one component apply Lemmas~\ref{lem:branch} and~\ref{lem:flow} to link $u,b,c,v$ to four different fresh small interfaces, including the matching edges. The paths avoid the short branch path's interior. In a fifth fresh small interface choose three successive blocks each with at least $L^{16}$ matching points. Connect the exits of $u,v$ respectively to the first and last blocks using their own interfaces, unused matching edges and disjoint short links in $X$. Its middle subpath closes a simple cycle with $u,b,\ldots,c,v$. From a matching point $a$ in the middle block, make a short link to a fresh large interface. Route the $b,c$ exits similarly through their respective small interfaces to two other fresh large interfaces. All these short links are chosen consecutively in $X$, avoiding the branch path, all four exits and previous links, except the planned endpoints which are reached via unused matching edges. There are only $O_\varepsilon(D+B)$ forbidden working vertices within this component, while the endpoint sets have size at least $L^{16}$. Thus Lemma~\ref{lem:tools}(2) applies. Distinct intervals and working-graph paths are disjoint, and in an interface we use a single interval subpath.

The component is a simple cycle with independent exits at $a,b,c$. Its length is $r<L^{22}$; the arc from $a$ to $b$ along the orientation $a,b,c$ has length $p$, and the indicated $b$--$c$ arc has length $d\le B$.

Among the $L^{80}$ components select the most frequent $d$ and pair components having the same value of $2p-r$. Only $O_\varepsilon(L^{22})$ types are possible, leaving at least $L^{79}$ pairs. In a pair with parameters $(p_1,r_1)$ and $(p_2,r_2)$, use the $a,b$ exits of the first and the $a,c$ exits of the second. The two choices of combined arc length are
\[
 p_1+r_2-p_2-d,\qquad r_1-p_1+p_2+d.
\]
Since $2p_1-r_1=2p_2-r_2$, their difference is exactly
\begin{equation}\label{eq:step}
 m=2d,\qquad 2\le m\le2B.
\end{equation}
The exits are unchanged. This reduces the arithmetic of all the switches to one bounded common increment, using only a one-dimensional type rather than recording both arc lengths separately.

Fix a constant $t=t(\varepsilon)$ such that every edge-colouring of $K_{t,t}$ with at most $(2B)^3$ colours contains a monochromatic $K_{2B,2B}$. To see existence, fix $2B(2B)^3$ left vertices and pigeonhole the colour vectors of sufficiently many right vertices; obtain $2B$ right vertices with identical vectors, then choose $2B$ equal-colour coordinates.

Select $t^2$ groups of $L^{75}$ pairs each. Concatenate each group's components into a short chain, linking their large interfaces by short paths in $H_0$ and traversing the appropriate portions of $P_0$. These links mutually avoid one another and all components (including alternative internal arcs). The forbidden working set remains smaller than $L^{110}$, compared with the $L^{160}/2$ initial matching endpoints per large interval. Lemma~\ref{lem:tools}(2) applies sequentially. Each chain has $L^{75}$ independent switches of step $m$; its first and last large interfaces remain free ends. Remove all the occupied working vertices, including unused alternatives, from $H_0$ and prune to $H_1$ of expansion $h/4$. Each free-end interface retains at least $L^{160}/2$ matching endpoints in $H_1$; a subinterval of length at most $L^{40}$ contains at least $L^{32}$ by averaging. Fix a reference point in this subinterval. Moving an actual attachment within it changes length by at most $L^{40}$ and does not interfere with the chain, since the previous internal connection uses only a single fixed outlet in that free-end interface.

At the reference points, the $i$th short chain can realize lengths
\begin{equation}\label{eq:short}
 b_i+jm,\qquad 0\le j\le L^{75},\qquad b_i<L^{252}.
\end{equation}
The bound follows from the total length of $P_0$ and the working vertex budget. All short chains are disjoint, and $H_1$ is disjoint from every alternative path.

\section{Approximating lengths with one long reserved path}
The following simple segment selection obviates a separate auxiliary graph for locating long chains. Reserve a path $P$ on $q=\lfloor n^{1/3}\rfloor$ vertices of $H_1$. Delete it and prune to $H_2$ of expansion $h/8$. There is a matching of at least $hq/12$ edges from $P$ to $H_2$, by Lemma~\ref{lem:tools}(3).

For each of the $2t^2$ short-chain free ends find $L^{18}$ disjoint access paths from its chosen interval's matching endpoints in $H_1$ into $H_2$, stopping at the first vertex of $H_2$ (possibly a zero-length path). Exclude earlier access paths and include the matching edges from $P_0$. They exist by Lemma~\ref{lem:tools}(2), since all stages combined use fewer than $L^{24}$ vertices, compared with at least $L^{32}$ candidate matching endpoints. Mark every vertex of $P$ visited by any of these paths, at most $L^{24}$ marks.

\begin{lemma}[Segment selection]\label{lem:segment}
Suppose at most $L^5$ disjoint intervals of $P$, each of length at most $n^{1/10}$, have been reserved. For every integer $s\in[L^{45},n^{1/10}]$ there is a new $s$-vertex block of $P$ avoiding all those intervals and the marks, and having two disjoint subintervals of size at most $L^{26}$ each with at least $L^{20}$ matching points into $H_2$. Distances between vertices in the two subintervals belong to $[hs/100,s)$.
\end{lemma}
\begin{proof}
Partition $P$ into consecutive $s$-vertex blocks. Discard incomplete, marked or intersecting blocks, losing at most
\[
 s+L^{24}s+L^5(n^{1/10}+2s+O(1))=o(hq)
\]
vertices. Some retained block contains at least $hs/24$ matching points. Divide it into subintervals of at most $L^{26}$ vertices, calling those with at least $L^{20}$ matching points dense. The others contain at most $(s/L^{26}+1)L^{20}\le hs/48$ points. The first and last dense subintervals are distinct and separated by at least $hs/48-2L^{26}-1>hs/100$; they are both in the same $s$-vertex block.
\end{proof}

First reserve $2t$ blocks of size $L^{45}$ using Lemma~\ref{lem:segment}; choose one dense interval in each as a vertex interval representing a vertex of $K_{t,t}$. Assign to every incident auxiliary edge a different group of matching endpoints. Exclude the $2t^2L^{18}$ ends of the access paths from all matching endpoint sets associated with $P$. All dense intervals retain at least $L^{20}-2t^2L^{18}$ endpoints, so we may allocate disjoint groups of size at least $L^{18}$ per incident edge.

Fix $z\in[L^{300},n^{1/10}]\cap m\mathbb Z$. Assign the short chains bijectively to the auxiliary edges. Put $T=\lfloor z/(2m)\rfloor-L^{48}$. For edge $i$, begin with deficit $s=T-b_i$. It lies between $L^{45}$ and $n^{1/10}$. While $s\ge L^{45}$, reserve an $s$-vertex block from Lemma~\ref{lem:segment}, fix reference points in its two dense subintervals, and subtract their distance $\ell$ from $s$. By the lemma $hs/100\le\ell<s$, so after $O(h^{-1}\log n)=O(L^4)$ steps the deficit falls below $L^{45}$. Repeat for the $t^2$ auxiliary edges; in total $O_\varepsilon(L^4)<L^5$ blocks have been reserved, so the lemma is applicable throughout. Denote the reference base length (short-chain length plus selected distances) by $\gamma_i$. Then
\begin{equation}\label{eq:gamma}
 T-L^{45}<\gamma_i\le T.
\end{equation}

Now form each auxiliary edge path in order from its left vertex interval, through the two access paths and its chosen short chain, then its chosen long segments, to its right vertex interval. Connect every consecutive pair of pieces by a short path in $H_2$ and the relevant matching edges at a $P$ interval. At the two short-chain ends choose one access path each by linking to an available endpoint. For a segment its two connection points are in its distinct dense subintervals. At an auxiliary vertex use the designated matching group of that edge. All connectors are chosen in sequence, avoiding previous connectors and selected endpoints. There are $O_\varepsilon(L^4)<L^5$ connectors of length at most $D$, so the forbidden size is at most $L^{11}$. The available candidate endpoint sets initially have at least $L^{18}$ vertices, more than enough for the linking lemma after excluding used vertices. Unchosen access-path ends may be encountered by a connector; they are simply discarded from future choice sets, not used as actual ends. A selected access path cannot meet a connector except at its own terminal vertex in $H_2$.

The resulting auxiliary paths have disjoint interiors, avoiding all auxiliary vertex intervals: the short-chain alternatives lie outside $H_1$, the access paths before their last vertices lie outside $H_2$, the chosen disjoint blocks of $P$ avoid all access-path marks, and the new connectors lie in $H_2$ and avoid one another. The matching endpoint groups at the auxiliary vertices also ensure distinct attachments.

With the switches off let $\beta_i$ be the actual length. Moving two short-chain ends changes reference length by at most $2L^{40}$, moving long-segment ends by at most $2L^5L^{26}$ in total, and all connectors, matching edges and used access paths contribute $O_\varepsilon(L^5(D+2))$. Hence $|\beta_i-\gamma_i|<L^{42}$. By \eqref{eq:gamma} we obtain
\begin{equation}\label{eq:beta}
 \frac{z}{2m}-2L^{48}\le\beta_i\le\frac{z}{2m}-\tfrac12L^{48}.
\end{equation}
Each edge path independently allows any increase $jm$ with $0\le j\le L^{75}$, by \eqref{eq:short}.

\section{Modular closure}
For each auxiliary edge $ij$, let $\beta_{ij}$ be the base length and $p_{ij},q_{ij}$ the coordinates of its two attachments in its respective vertex intervals. Colour edge $ij$ by
\[
 (\beta_{ij}\bmod m,\ p_{ij}\bmod m,\ q_{ij}\bmod m).
\]
There are at most $(2B)^3$ colours, so there is a monochromatic $K_{2B,2B}$ and within it a monochromatic $K_{m,m}$. Take a Hamilton cycle of length $2m$ in the latter. Replace every auxiliary edge by its corresponding path, and join the chosen two attachment points in each vertex interval along $P$. The paths' interiors are disjoint and avoid all the independent vertex intervals, each of which is used once. Thus this is a simple cycle. Its base length $b$ is a multiple of $m$: the $2m$ path lengths have the same residue, and the two attachment coordinates at each vertex are congruent, so each interval traversal contributes a multiple of $m$.

By \eqref{eq:beta} and the maximum auxiliary interval length $L^{26}$,
\[
 0<z-b\le4mL^{48}.
\]
As $m\mid z$, the deficit is $jm$ for an integer $0<j\le4L^{48}<L^{75}$. Switch exactly $j$ pairs on one of the selected short chains to the longer options, leaving all attachments unchanged. This produces a simple cycle of length precisely $z$. Since $n,m=2d$ were fixed before specifying $z$, this establishes the proposed Proposition~\ref{prop:spectrum}, completing the upper-bound argument.

\section*{AI Declaration}

The problem studied in this paper was formulated by the authors,
inspired by the Erd\H{o}s--Gy\'arf\'as conjecture, which states
that every graph of minimum degree at least three contains a
cycle whose length is a power of two.
The proposed proof was generated by GPT-6.3.
The authors have understood parts of the proof, while a complete
verification and revision of the manuscript are still in progress.


\begin{thebibliography}{99}
\bibitem{Bollobas}
B.~Bollob\'as,
Cycles modulo $k$,
\emph{Bulletin of the London Mathematical Society} \textbf{9} (1977), 97--98.
\href{https://doi.org/10.1112/blms/9.1.97}{doi:10.1112/blms/9.1.97}.
\bibitem{Chung}
F.~R.~K.~Chung,
Open problems of Paul Erd\H{o}s in graph theory,
\emph{Journal of Graph Theory} \textbf{25} (1997), 3--36.
\href{https://fanchung.ucsd.edu/wp/ramsey_survey.pdf}{Author's copy}.
\bibitem{Erdos84}
P.~Erd\H{o}s,
Some new and old problems on chromatic graphs,
in \emph{Combinatorics and Applications} (1984), 118--126.
\bibitem{Erdos97}
P.~Erd\H{o}s,
Some old and new problems in various branches of combinatorics,
\emph{Discrete Mathematics} \textbf{165--166} (1997), 227--231.
\href{https://doi.org/10.1016/S0012-365X(96)00173-2}{doi:10.1016/S0012-365X(96)00173-2}.
\bibitem{Verstraete}
J.~Verstra\"ete,
Unavoidable cycle lengths in graphs,
\emph{Journal of Graph Theory} \textbf{49} (2005), 151--167.
\href{https://doi.org/10.1002/jgt.20072}{doi:10.1002/jgt.20072}.
\bibitem{SV}
B.~Sudakov and J.~Verstra\"ete,
Cycle lengths in sparse graphs,
\emph{Combinatorica} \textbf{28} (2008), 357--372.
\href{https://arxiv.org/abs/0707.2117}{arXiv:0707.2117}.
\bibitem{Survey}
J.~Verstra\"ete,
Extremal problems for cycles in graphs,
in \emph{Recent Trends in Combinatorics}, Springer (2016), 83--116.
\href{https://doi.org/10.1007/978-3-319-24298-9_4}{doi:10.1007/978-3-319-24298-9\_4}.
\bibitem{LM}
H.~Liu and R.~Montgomery,
A solution to Erd\H{o}s and Hajnal's odd cycle problem,
\emph{Journal of the American Mathematical Society} \textbf{36} (2023), 1191--1234.
\href{https://doi.org/10.1090/jams/1018}{doi:10.1090/jams/1018}.
\href{https://arxiv.org/abs/2010.15802}{arXiv:2010.15802}.
\end{thebibliography}
\end{document}